\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,booktabs,graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks,pdfauthor={Jason Davies},pdftitle={Completing rectangle-free arrays to projective planes}]{hyperref}
\newcommand{\PG}{\mathrm{PG}}
\allowdisplaybreaks[1]
\title{Completing rectangle-free arrays\\[3pt] to projective planes}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\bfseries\@title\par}
  \vspace{5pt}
  {\large\@author\par}
  \end{center}}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\clubpenalty=10000
\widowpenalty=10000
\maketitle
\begin{abstract}
For $N=q^2+q+1$ we study the maximum number $z(m,N)$ of marks
in an $m\times N$ array with no marked rectangle. We prove
$z(m,N)\le qm+\max\{m,q^2+1\}$ for $q\ge2$ and $1\le m\le N$,
answering Question~3.13 of Damásdi, Héger and Szőnyi.
Every array with more than $qm+q^2+1$ marks completes uniquely to
a projective plane of order $q$. For $2\le m<q^2$, equality at this
threshold occurs precisely when $m=q^2+1-\sqrt q$ and a plane of
order $q$ contains a subplane of order $\sqrt q$.
We also prove unique completion with both rows and columns missing.
When a plane of order $q$ exists and $b,c\le\sqrt q/3$, this determines
$z(N-b,N-c)$ in terms of incidences between $b$ points and $c$ lines.
\end{abstract}

\section{The bound with all columns retained}\label{oneside}

A set of marks in an $m\times n$ array is \emph{rectangle-free} if no
two rows share two marked columns. Its maximum size is the Zarankiewicz
number $z(m,n)=z(m,n;2,2)$. Write $z(n)=z(n,n)$. Throughout,
$q\ge2$ is an integer and $N=q^2+q+1$.

A projective plane of order $q$ has $N$ points and $N$ lines. Each
line contains $q+1$ points, each point lies on $q+1$ lines and each
pair of points determines one line. Its incidence matrix is
rectangle-free. A \emph{completion} embeds the array in such a matrix,
preserving its marks and allowing new marks even in old cells.
Uniqueness allows relabelling the new rows and columns.
We ask how many marks force such a completion.

View the $N$ columns as points and each row as a set of points.
Damásdi, Héger and Szőnyi \cite[Theorem~3.11]{DHS} proved
$z(m,N)\le(q+1)m$ for $q\ge15$ and $m\ge N-q/2$, with $m\le N$.
They asked whether the bound holds at $m=q^2+1$ for all large $q$
\cite[Question~3.13]{DHS}. We answer this for every $q\ge2$.
One row earlier, their affine-plane construction is already optimal
whenever a plane of order $q$ exists.

Put $T_m=qm+q^2+1$. At $m=q^2+1$ this equals the plane count $(q+1)m$.

\textbf{Theorem 1.}
\emph{For integers $q\ge2$ and $1\le m\le N$,}
\begin{equation}
 z(m,N)\le \max\{(q+1)m,T_m\}. \label{boundary}
\end{equation}
\emph{If a plane of order $q$ exists, equality holds for $q^2\le m\le N$.
In particular, in these orders}
\[
 z(q^2,N)=(q+1)q^2+1,\qquad z(q^2+1,N)=(q+1)(q^2+1).
\]

At $T_m$ marks a single row can be too long for any completion.
For $2\le m<q^2$ we classify all such arrays (Theorem~2).
Above $T_m$ the array determines a unique plane (Theorem~3).
Sections~\ref{criterion}--\ref{limits} allow both rows and columns to be missing.

\emph{Proof.}
Call a row \emph{short} if it has at most $q$ marks and \emph{heavy}
otherwise. A heavy row is \emph{full} at $q+1$ marks and \emph{long}
above $q+1$. We show that above $T_m$ there are more than $q^2+1$
heavy rows and all are full.

Discard the short rows. The $h$ remaining rows, called lines, have
$E>E_0:=qh+q^2+1$ marks. Thus $h\ge1$. Counting ordered pairs of lines at the points
and applying Cauchy--Schwarz gives $E(E-N)\le Nh(h-1)$. Since $E_0\ge N$,
\[
 0>E_0(E_0-N)-Nh(h-1)=(h-1)\big(q^3+q-(q+1)h\big),
\]
so $h>q^2-q+1$.

If $q+1$ lines pass through a point, they cover all other points
exactly once. Each then has length $q+1$, and any line avoiding the
point has the same length since it meets each of these lines at most
once. For $h>q^2+1$ such a point exists, as $(q+1)(q^2+1)=qN+1$.

Suppose instead that $h=q^2+1-k$ with $0\le k<q$. Write
\[
 u=E-E_0,\qquad p_L=|L|-q-1,\qquad P=\sum_L p_L=k+u.
\]
Since $u>0$, some line has length greater than $q+1$, so at most $q$
lines pass through each point. Compare the shortage of lines through
a point with their total excess length. Put
\[
 y_x=q-\deg(x)\ge0,\qquad p_x=\sum_{L\ni x}p_L.
\]
We have
\[
 \sum_x y_x=qk-u-1<(q+1)P\le\sum_x p_x.
\]
The idea is to start at a point of minimum ratio $y_x/p_x$ and find
an unjoined point with an even smaller ratio. First, for any $x$,
put $y=y_x$, $p=p_x$ and let $U_x$ consist of the
other points not joined to $x$. The $q-y$ lines through $x$ give
$|U_x|=q(y+1)-p$. A line $L$ avoiding $x$ meets them in at most $q-y$
points, so $|L\cap U_x|\ge y+1+p_L$. Count incidences on $U_x$ first
with weights $p_L$ and then without. Since $p_L^2\ge p_L$, we obtain
\begin{equation}\label{unjoinedcount}
 \begin{aligned}
 \sum_{z\in U_x}p_z&\ge(y+2)(P-p),\\
 \sum_{z\in U_x}y_z&\le q|U_x|-(h-q+y)(y+1)-(P-p)\\
 &=y(P-p)-(y+1)u-(q-1-y)(p-y-1).
 \end{aligned}
\end{equation}
The second inequality is an equality precisely when every line $L$
avoiding $x$ meets $U_x$ in exactly $y+1+p_L$ points.

Now minimise $y_x/p_x$ for $p_x>0$. The totals give $p\ge y+1$.
By minimality $yp_z\le py_z$ for every $z$, so
\begin{equation}\label{ratio}
 \begin{aligned}
 0&\ge \sum_{z\in U_x}(yp_z-py_z)\\
  &\ge y(P-p)+\big(p+y(y+1)\big)u+(p-y-1)\big(p(q-1)-yk\big).
 \end{aligned}
\end{equation}
Since $k\le q-1$ and $u>0$, the last expression is positive, a contradiction.
This proves \eqref{boundary}.

If a plane of order $q$ exists, keep any $m$ of its rows for $m\ge q^2+1$.
For $m=q^2$ use an affine plane and a singleton column
\cite[Remark~3.12]{DHS}. More generally, for $q^2\le m\le N$
delete $N-m$ rows through one point, erase its column and put a
single mark back in that column in a row originally avoiding the point.
This gives a rectangle-free array with
\[
 (q+1)m-\big(q+1-(N-m)\big)+1=qm+q^2+1
\]
marks. The row of length $q+2$ rules out completion. \hfill$\square$

\section{Equality below the affine plane}\label{below}

We first explain how a single point can force a missing line. In a family of lines, a point on $d$ lines
has \emph{defect} $q+1-d$. Points of defect zero are \emph{full} and those
of defect one are \emph{ordinary}.

\textbf{Restoring lines.}
\emph{Suppose $N-r$ sets of size $q+1$ on $N$ points meet pairwise
in exactly one point, where $0\le r\le q+1$. They extend uniquely
to the lines of a plane of order $q$.}

\emph{Proof.}
If $x$ is ordinary, the $q$ lines through it cover all but $q$ points.
Together with $x$, those uncovered points form the only possible
new line through $x$. Each old line avoiding $x$ meets the $q$ lines
through it in distinct points and so contains exactly one uncovered
point. The enlarged family still meets pairwise once.

To justify repeating this step, let $d_x$ be the degrees and
$f_x=q+1-d_x$. We have $d_x\le q+1$, since each line through $x$
accounts for $q$ other points. Counting incidences and ordered
pairs of lines gives
\[
 \sum_x d_x=(N-r)(q+1),\qquad
 \sum_x d_x(d_x-1)=(N-r)(N-r-1).
\]
Hence $\sum_x f_x=r(q+1)$ and $\sum_x f_x(f_x-1)=r(r-1)$.
For $0<r\le q+1$ the latter sum is smaller, so there is an ordinary
point. At $r=0$ every point is full, and every two points are joined.
\hfill$\square$

\textbf{Extra steps.}
Suppose instead that $r+d$ lines are missing, where $0\le r\le q+1$
and $d\ge0$. If at least $d(q+1)$ points are ordinary, we can take
$d$ steps before applying the result above, since each forced line
affects only $q+1$ points.

\textbf{Theorem 2.}
\emph{For $q\ge2$ and $2\le m<q^2$, put $s=q^2+1-m$. Then}
\[
 z(m,N)=T_m
 \quad\Longleftrightarrow\quad
 \begin{gathered}
 q=s^2\ \text{and some plane of order }q\\[-2pt]
 \text{contains a subplane of order }s.
 \end{gathered}
\]
\emph{Every array attaining $T_m$ is obtained by replacing the lines
of such a subplane by one row consisting of all its points. In particular
$z(s^4+1-s,s^4+s^2+1)=T_{s^4+1-s}$ for every prime power $s$.}

\emph{Proof.}
In a plane of order $q=s^2$, remove the $q+s+1$ lines of a subplane of
order $s$ and insert its point set as one row. Every pair in the new row
had its join removed. There are $m=q^2+1-s$ rows and
$(q+1)(m-1)+q+s+1=T_m$ marks. For prime powers $s$ use
$\PG(2,s)\subset\PG(2,s^2)$. Figure~\ref{fig:subplane} shows the first case.

\begin{figure}[!htb]
\centering
\includegraphics[width=.94\linewidth]{figures/subplane.pdf}
\caption{The construction for $z(15,21)$. The first seven columns
represent the points of a Fano subplane of $\PG(2,4)$. Replace the
seven shaded rows in (a) by one row on the seven subplane points in
(b), keeping the fourteen rows below them.}
\label{fig:subplane}
\end{figure}

For the converse, suppose there are $T_m$ marks, allowing $m=q^2$
as well. Every row has length at least $q$ by applying Theorem~1
after deleting it. Discard the short rows as before. The remaining
$h$ lines have $E=qh+q^2+1>0$ marks. A single remaining line would
contain every point, leaving no room for a second row of length $q$.
Thus $h\ge2$ and the pair count again gives $h>q^2-q+1$.

\textit{Only one line has excess length.}
Use the notation of Theorem~1 with $u=0$, $1\le k=q^2+1-h<q$
and $P=k$. At the point $x$ of minimum
ratio, \eqref{ratio} gives
\[
 0\ge y(k-p)+(p-y-1)\big(p(q-1)-yk\big).
\]
Since $p(q-1)-yk\ge q-1>0$, we have $p=y+1$ and either $p=k$ or $y=0$.

If $p=k$, all long lines pass through $x$. Were there two, every
$z\ne x$ would have $p_z<k$, so $y_z\ge(k-1)p_z/k$ would imply
$y_z\ge p_z$ by integrality. This contradicts
$\sum_z(p_z-y_z)\ge k+1$.

Suppose $y=0$, $p=1$. Put $C_x=U_x\cup\{x\}$. Then $|C_x|=q$.
In \eqref{unjoinedcount}
the upper bound on $\sum_{z\in U_x}y_z$ is zero. Hence every point
of $C_x$ has $y_z=0$ and every line $J$ avoiding $x$ meets $C_x$
in exactly $1+p_J$ points. In particular every line of length $q+1$
meets $C_x$ once.

A second long line $J$ would avoid $x$. It contains at least two points
$z,w$ of $C_x$. At each of them \eqref{unjoinedcount} gives $p_z=p_w=1$,
since $y_z=y_w=0$ and both weights are positive. Thus $p_J=1$ and
$J\cap C_x=\{z,w\}$. The only point of $C_x$ other than $z$ joined
to $z$ is $w$. Consequently $C_x\setminus C_z=\{w\}$. The same argument
at $z$ gives $|C_z|=q$ and the same intersection counts.
Thus $C_z\setminus C_x$ also has size one. The $q-1$ lines through $w$
other than $J$ each meet both sets $C_x,C_z$ once, so all contain
the unique point of $C_z\setminus C_x$. This is impossible since
$q>k\ge2$.

\textit{The size of the long line.}
Write $L$ for the unique long line, of length $q+1+k$. Summing the
degrees on $L$ and using the fact that each other line meets it at
most once gives
\[
 \sum_{x\in L}y_x\ge(q-1)|L|-(h-1)=qk-1=\sum_x y_x.
\]
Thus every other line meets $L$ once and every point off $L$ lies
on $q$ lines. On $L$ we have $p_x=k$, so \eqref{unjoinedcount} gives
$y_x\ge k-1$. It follows that
\begin{equation}
 \sum_{x\in L}(y_x-k+1)=q-k^2\ge0. \label{squarecost}
\end{equation}

Let $\Omega$ be the $q^2-k$ points outside $L$. Each $z\in\Omega$ is
joined to $q(q-1)$ other points of $\Omega$, leaving $q-k$ points
including $z$ itself. A discarded row meets $L$ at most once, so would
contain at least $q-1$ mutually unjoined points of $\Omega$. This forces
$k=1$, in which case $h=q^2\ge m$ and there is no discarded row either.
Thus $h=m$. At $m=q^2$ we have proved that one row has length $q+2$
and all others length $q+1$.

Now $m<q^2$ and $k=s\ge2$. By \eqref{squarecost} at least two points
$x,x'$ of $L$ have $y_x=y_{x'}=k-1$. For each such $x$,
$U_x\subseteq\Omega$ has size $k(q-1)$ and every line avoiding $x$
meets $U_x$ in exactly $k$ points, again by equality in
\eqref{unjoinedcount}. The $q-k$ lines through $x'$ other than $L$
therefore give
\[
 |U_x\cap U_{x'}|=k(q-1)-k(q-k)=k(k-1)>0.
\]
Each point of $\Omega\setminus U_x$ is joined to every point of $U_x$,
since its $q-1$ lines avoiding $x$ cover $k(q-1)$ points there.
Hence the intersection contains, with any one point, all its unjoined
neighbours in $\Omega$. Thus $k(k-1)\ge q-k$, forcing $q=k^2$.

\textit{Recovering the subplane.}
Equality in \eqref{squarecost} gives $y_x=k-1$ everywhere on $L$.
Each line $J\ne L$ now meets all other lines, since
\[
 \sum_{z\in J}(\deg(z)-1)=(q+1)(q-1)-(k-1)=h-1.
\]
Remove $L$. The remaining lines meet pairwise and $q+1+k$ lines
are missing. All $q^2-k\ge k(q+1)$ points of $\Omega$ are ordinary,
enough for the $k$ extra steps needed to restore the lines.

Every point of $L$ now lies on $k+1$ added lines. The set $L$ and the
added lines both have size $k^2+k+1$. Every pair of points of $L$ has
its join among those lines. Counting pairs shows that the average of
$a(a-1)$, where $a$ counts points of $L$ on an added line, is $k(k+1)$.
Since the average of $a$ is $k+1$, its variance is zero. These points
and lines therefore form the required subplane. \hfill$\square$

\textbf{One row below $q^2$.}
Whenever a plane of order $q$ exists,
\[
 z(q^2-1,N)=(q+1)(q^2-1)+1+\mathbf1_{\{q=4\}}.
\]
Indeed the only possible exception to $z(m,N)\le T_m-1$ at this row
count has $s=2$ and $q=4$, where $z(15,21)=77$. Otherwise delete a
row of length $q+1$ from the affine example of Theorem~1.

\section{Unique completion above the bound}\label{above}
\textbf{Theorem 3.}
\emph{Let $q\ge2$ and $1\le m\le N$. Every rectangle-free
$m\times N$ array with more than $qm+q^2+1$ marks has a unique
completion to a plane of order $q$. The threshold is sharp whenever
a plane exists and $q^2\le m\le N$. If no plane of order $q$ exists,
then}
\[
 z(m,N)\le qm+q^2+1,\qquad z(N)\le(q+1)N-q.
\]

\emph{Proof.}
Sharpness follows from the construction in Theorem~1, and the upper bounds
follow from completion. Put $m=N-b$. The threshold condition says
that the array has at least $(q+1)m-t$ marks for some integer $t\ge0$
with $b+t<q$.

Discard all $k$ short rows. By the proof of Theorem~1, the remaining
$N-r$ lines have length $q+1$, where $r=b+k<q$. The short rows have
total defect at most $t$. We first show that the remaining lines meet
pairwise. For $q\ge15$ this follows from the embedding theorem of
Metsch \cite[Result~3.9]{DHS}. We give a direct proof for all $q\ge2$.

A disjoint pair would force at least two lines consisting entirely of
points of defect at least two. Removing all such lines leaves an
intersecting family that we can complete. Counting pairs of newly
added lines then shows that at most one line could have been removed.

\subsection*{Counting disjoint pairs}
Put $s=q+1-r\ge2$ and let $f_x=q+1-\deg(x)$ be the defect of point $x$.
The lines through $x$ cover $q$ other points each, so $f_x\ge0$.
Also $\sum_x f_x=r(q+1)$. Write $\mu_L$ for the number of lines
disjoint from $L$ and $M=\sum_L\mu_L$. Counting first on $L$ and
then over all lines gives
\begin{equation}
 \mu_L=\sum_{x\in L} f_x-r,\qquad
 M+\sum_x f_x(f_x-1)=r(r-1). \label{misspairs}
\end{equation}
Call a line \emph{bad} if $\mu_L>0$ and \emph{good} otherwise.
Every point on a bad line has positive defect, since the $q+1$ lines
through a full point cover all points. Thus a bad line misses at least
$s$ lines.

Let $C_x$ consist of $x$ and the $qf_x$ points not joined to it.
For $f_x>0$ every member of $C_x$ has positive defect. Summing
\eqref{misspairs} over the lines through $x$ counts each point outside
$C_x$ once, giving
\begin{equation}
 A_x+\sum_{y\in C_x\setminus\{x\}}(f_y-1)=f_x(r-f_x),
 \qquad A_x=\sum_{L\ni x}\mu_L. \label{localmiss}
\end{equation}
Let $a_x,g_x$ count the bad and good lines through $x$, respectively.
For $f_x>0$ each bad line through $x$ misses at least $s-1+f_x$ lines.
Hence
\[
 a_x(s-1+f_x)\le f_x(r-f_x),\qquad
 (g_x-1)(s-1+f_x)\ge q(s-1).
\]
In particular $g_x\ge2$. At an ordinary point $x$ (that is, $f_x=1$)
we have $2(a_x-1)+\mu_L\le A_x\le r-1\le q-2$ for every $L\ni x$,
so $2g_x\ge q+\mu_L$.

\subsection*{The line forced by an ordinary point}
Fix an ordinary point $x$. Then $|C_x|=q+1$.
For each line $L$ let $t_L$ count the lines through $x$ disjoint from $L$.
If $x\notin L$, the $q-t_L$ lines through $x$ that meet $L$ do so at distinct points.
Thus, including the case $x\in L$,
\begin{equation}
 |L\cap C_x|=1+t_L,\qquad \sum_L t_L=A_x. \label{traceforced}
\end{equation}
Let $O_x$ be the ordinary points of $C_x$. By \eqref{localmiss},
$|O_x|\ge q+1-(r-1-A_x)=s+1+A_x$. For $y\in O_x$ put
\[
 D_{xy}=|C_x\setminus C_y|=|C_y\setminus C_x|=\sum_{L\ni y} t_L.
\]
Indeed the sum counts the points of $C_x$ other than $y$ joined to $y$.
If $z\in C_x\setminus C_y$, each good line through $z$ meets $C_x$
only in $z$ and meets $C_y$ once, by \eqref{traceforced} at $x$ and $y$.
These intersections with $C_y$ are distinct, so $D_{xy}\ge g_z\ge2$.

No line $L$ contains distinct $y,z\in O_x$. Otherwise
$z\in C_x\setminus C_y$ and $y\in C_x\setminus C_z$. The sums for
$D_{xy}$ and $D_{xz}$ share only the term $t_L$, giving
\[
 q+\mu_L\le g_y+g_z\le D_{xy}+D_{xz}
 \le A_x+t_L\le r-1+\mu_L,
\]
a contradiction. Consequently $O_x\subseteq O_y$ for each $y\in O_x$,
and equality follows by symmetry. Moreover
\[
 \sum_{y\in O_x}D_{xy}\le A_x<|O_x|.
\]
Each positive summand is at least two. Thus more than half the points
$z$ of $O_x$ satisfy $C_z=C_x$. Applying this also at $y\in O_x$,
the two majorities intersect, so $C_y=C_x$.

If $L,K$ are disjoint and $x\in L$ is ordinary, then
$|K\cap C_x|\ge2$. For each $y\in O_x$ we have $C_y=C_x$, so
\eqref{traceforced} gives a line through $y$ disjoint from $K$.
These lines are distinct. Thus $\mu_K\ge|O_x|>A_x\ge\mu_L$.
By symmetry, two disjoint lines cannot both contain ordinary points.

\subsection*{Setting aside lines with no ordinary points}
Let $\mathcal D$ consist of the lines on which every point has defect
at least two, and put $d=|\mathcal D|$. Each disjoint pair contains
a member of $\mathcal D$. If any disjoint pair exists, then $d\ge s$.
Indeed, if a bad line contains an ordinary point, take the lines it
misses. Otherwise all bad lines belong to $\mathcal D$.

Each member of $\mathcal D$ misses at least $2(q+1)-r=q+1+s$
lines. Hence $d(q+1+s)\le M\le r(r-1)$, so $d<q$.
Let $e$ count unordered intersecting pairs within $\mathcal D$.
Counting disjoint pairs in both orders and correcting for internal
pairs, then bounding the size of the union of $\mathcal D$, gives
\[
 M\ge2d(q+1+s)-2\left(\binom d2-e\right),\qquad
 \sum_x f_x(f_x-1)\ge2\big(d(q+1)-e\big).
\]
By \eqref{misspairs}, $r(r-1)\ge d(4q+5+2s-d)$, whence $3d<q$.

Remove $\mathcal D$. The remaining lines meet pairwise once, and
no ordinary point has lost a line. There were at least
\[
 \sum_x f_x(2-f_x)=r(q+2-r)+M\ge d(q+1)
\]
ordinary points. With $r+d$ lines missing and $r<q$, this suffices
for the $d$ extra steps of Section~\ref{below} and hence for completion.

\subsection*{Counting pairs of added lines}
Let $\mathcal B$ be the $B=r+d<4q/3-1$ lines added in all.
For $K\in\mathcal D$ every pair of points of $K$ has its join in
$\mathcal B$, since no retained line contains two of them. Each
$z\in K$ lies on $\rho_z\ge3$ lines of $\mathcal B$, having had
defect at least two even before removing $K$. We claim that for
every $q$-element subset $S$ of $K$,
\begin{equation}
 \sum_{z\in S}\rho_z(\rho_z-1)\ge q^2. \label{secants}
\end{equation}

Take $L\in\mathcal B$ maximising $|K\cap L|=u+1$. Then $u\ge1$.
The joins from $z\in K$ to the other $q$ points give $u\rho_z\ge q$.
For $z\notin L$ the joins to $K\cap L$ give $\rho_z\ge u+1$.
Put $\delta=\max\{0,u(u+1)-q\}$. We have
\[
 \rho_z(\rho_z-1)\ge
 \begin{cases}
 q-\delta & z\in K\cap L,\\
 q+\delta & z\in K\setminus L.
 \end{cases}
\]
Indeed, when $\delta=0$ we have $\rho_z\ge u+1$ everywhere. Otherwise
$(\rho_z-u)(\rho_z-u-1)\ge0$ gives
$\rho_z(\rho_z-1)\ge2u\rho_z-u(u+1)\ge q-\delta$.
Off $L$ we have the stronger bound $u(u+1)$.

If $2(u+1)\le q$, at least half of $S$ lies off $L$, proving
\eqref{secants}. Otherwise $2u+1\ge q$. Through each point of
$K\cap L$ pass at least two further lines of $\mathcal B$, all distinct.
Thus $2(u+1)\le B-1$, giving $3(u+1)\le2q-3$.
Together the inequalities force $q\ge9$ and $|S\setminus L|\ge4$.
Four points off $L$ already contribute $4u(u+1)\ge q^2-1$,
and any fifth point proves \eqref{secants}.

Two members of $\mathcal D$ would have disjoint $q$-element subsets.
Their contributions to \eqref{secants} count distinct ordered pairs
of lines of $\mathcal B$, so $B(B-1)\ge2q^2$, impossible.
Thus $d\le1<s$ and there are no disjoint pairs.

\subsection*{Restoring the short rows}
All $N-r$ lines therefore complete uniquely by Section~\ref{below}.
Each short row contains at least $q+1-(t-k+1)=q-t+k>r$ points, since
each of the other $k-1$ short rows lacks at least one mark.
All joins of pairs in this row are among the $r$ added lines, so
its points are collinear by the de Bruijn--Erd\H{o}s theorem \cite{dBE}.
Indeed, if they were not, the incidence matrix of these points against
their joining lines would have row Gram matrix equal to the all-ones matrix plus a positive
diagonal matrix, forcing at least as many lines as points. Two short
rows assigned the same line
would share at least $q+1-t\ge2$ points. This proves existence and
uniqueness. \hfill$\square$

For example, the gap from $(q+1)N$ is at least $q$ whenever
$q\equiv6\pmod{36}$. Indeed $q\equiv2\pmod4$ and $3$ divides $q$
exactly once, so $q$ is not a sum of two squares. The Bruck--Ryser
theorem \cite{BR} therefore excludes a plane of this order.

\section{Recovering missing columns}\label{criterion}

Deleting $b$ rows and $c$ columns with $e$ mutual incidences from a
plane leaves $(q+1)(N-b-c)+e$ marks. We will recover the plane even
when some further marks are missing. Two rows \emph{meet} if they
share a marked column and \emph{miss} otherwise. The same terminology
applies to columns. Write $i\sim j$ for a mark in row $i$, column $j$.

Let $M$ be a rectangle-free zero--one matrix with $N-b$ rows and $N-c$
columns, where $b,c\ge0$. Suppose all degrees are at most $q+1$.
The \emph{defect} of a vertex is $q+1$ minus its degree. Call vertices
of defect zero \emph{full} and those of defect one \emph{ordinary}.
Write $\lambda,\lambda'$ for the vectors of row and column defects.
With $J$ an all-ones matrix of the indicated size, put
\[
 W=J+qI-MM^{\mathsf T},\qquad W'=J+qI-M^{\mathsf T}M.
\]
The diagonal of $W$ is $\lambda$. Off the diagonal, $W_{ix}=1$ if
rows $i,x$ miss one another and $0$ if they meet. The same description
holds for $W'$ on columns. Associativity gives
\begin{equation}
 WM-MW'=\lambda\mathbf1^{\mathsf T}-\mathbf1(\lambda')^{\mathsf T}.
 \label{commute}
\end{equation}
For an ordinary row $i$ let $C_i$ consist of $i$ and the rows it misses.
Thus the $i$th row of $W$ is the indicator of $C_i$.

Call a column a \emph{test column} if it is full and meets every
other column. For such a column $j$, \eqref{commute} and a count of
the columns it meets give
\begin{equation}
 \sum_{x\sim j}W_{ix}=\lambda_i,\qquad
 \sum_{x\sim j}\lambda_x=q(q+1)-(N-c-1)=c. \label{partition}
\end{equation}

\textbf{Lemma 4 (completion criterion).}
\emph{Let $b\le q+1$. Suppose that}
\begin{enumerate}
\item \emph{every full row meets every other row, and every nonfull
column contains a full row,}
\item \emph{some test column contains no row of defect at least two,
and each row of defect at least two lies on a test column containing
no other such row,}
\item \emph{if $i,j$ are ordinary and $j\in C_i$, then $C_i=C_j$.}
\end{enumerate}
\emph{Then $M$ has a unique completion, with no further marks in old cells.}

\emph{Proof.}
A full column has no room for another mark. Adding a mark to a nonfull
column would create a rectangle with a full row by condition 1.

Let $U$ have the indicators of the distinct sets $C_i$ as columns.
Each ordinary row belongs to exactly one set by condition 3, and full
rows belong to none. By \eqref{partition} every test column meets each
set once. The first test column in condition 2 therefore counts exactly
$c$ sets. On a test column isolating a row $x$ of defect at least two,
every other row belongs to as many sets as its defect. Counting again
gives $x$ membership in exactly $\lambda_x$ sets.

We claim $W=UU^{\mathsf T}$. The two matrices agree on ordinary and
full rows, hence also on the corresponding columns. For a test column
$m_j$ we have $Wm_j=\lambda$ and $U^{\mathsf T}m_j=\mathbf1$, so
$UU^{\mathsf T}m_j=U\mathbf1=\lambda$. Condition 2 isolates each
remaining column of $W-UU^{\mathsf T}$, proving the claim.

Thus the rows of $[\,M\ U\,]$ have size $q+1$ on $N$ columns and meet
pairwise once. The restoring lines argument in Section~\ref{below}, with columns
as points, completes them uniquely. In any completion the unique new column through an ordinary
row $i$ must contain precisely $C_i$ among the old rows. Hence the $c$
columns of $U$ are forced. \hfill$\square$

\section{Completion near the deletion bound}\label{stability}

\textbf{Theorem 5.}
\emph{Let $q\ge2$ and $b,c,t\ge0$ be integers. Put $m=\max\{b,c\}$ and
$K=m^2+t$. If $9K\le q$, every rectangle-free $(N-b)\times(N-c)$ array with at least
$(q+1)(N-b-c)-t$ marks has a unique completion to a plane of order $q$.}

The theorem allows missing points, missing lines and holes among the
retained incidences. With all columns retained, Theorem~3 gives
the sharp condition $b+t<q$ whenever a plane exists.

\emph{Proof.}
If $K=0$, the pair bound forces every degree to be $q+1$, giving
the plane itself. Assume $1\le K\le q/9$.
We first bound every degree by $q+1$ and show that fewer than $3K/2$
vertices on each side are exceptional. Among the remaining rows,
two ordinary rows that miss one another must determine the same missing
column. A disagreement would force more meetings than the degree bounds
allow. We then apply Lemma~4 and restore the exceptional rows.

\subsection*{Concentration of the degrees}
Let $M$ have $p=N-b$ rows, $\ell=N-c$ columns and $e$ marks. Put
\[
 a=p-(q+1)c-t\ge q(q-m),\qquad e\ge qp+a.
\]
Write $d_i$ for the row degrees. Let $h=a+u$ count the heavy rows
($d_i>q$) and $H=(q+1)h+P$ be their total degree.
Then $P\ge0$ and $u+P\ge\sum_{d_i\le q}(q-d_i)\ge0$.
Counting pairs of columns gives
\[
 \sum_i(d_i-q)^2\le \ell(\ell-1)-(2q-1)(qp+a)+pq^2
 \le (b+1)N+2qt\le (b+2)N.
\]
Since $\sum_{i\ {\rm heavy}}(d_i-q)\ge a$, Cauchy--Schwarz gives
$\ell/h\le(b+2)(N/a)^2\le5(m+2)/3$, using $N/a\le91/72$.

Let $x_j$ count heavy rows in column $j$. Counting ordered pairs of
heavy rows gives $\sum_j x_j(x_j-1)\le h(h-1)$, so
$H^2-\ell H\le\ell h(h-1)$. Substituting for $H$ and dividing by $h$ gives
\[
 (q+c)(u+P)+(q+2-c-\ell/h)P+P^2/h
 \le \ell q-(q+c)a=(q+c)B-c(c-1)^2,
\]
where $B=t+b+c(c-1)\le K$. Since $q+2-c-\ell/h\ge(q+c)/2$,
we get $u+P\le K$ and $P\le2K$.

Expand the same pair count about $w=q+1-c$. With $\epsilon_j=|x_j-w|$,
\begin{equation}
 \begin{aligned}
 V:=\sum_j\epsilon_j^2
 &\le h(h-1)-(2w-1)H+\ell w^2\\
 &=q(B-u)+(b+t-u)^2-c(c-1)^2-(2q+1-2c)P\\
 &\le(q+K)K=:V_0 .
 \end{aligned}\label{variance}
\end{equation}
Indeed $-u\le P$ and $|b+t-u|\le K+P$, so the excess over
$V_0$ is at most $(2K+P+2c-q-1)P\le0$.

Since $m-1\le K/4$, every column meets at least
$q-K/4-\sqrt{V_0}>11q/18$ heavy rows. Dually each row meets
more than $11q/18$ heavy columns and the total column shortfall below
$q$ is at most $K$. A row of degree at least $q+2$ would therefore
meet at least $(q-1)(q+2)+11q/18-K>p-1$ other rows. Dually no column
has degree above $q+1$. Thus heavy vertices are precisely the full
vertices. Now $P=0$, so at most $u$ rows have defect at least two and
\begin{equation}
 0\le u\le K,\qquad V\le V_0-qu . \label{variance2}
\end{equation}
Indeed $b+t,u\in[0,K]$, so $(b+t-u)^2\le K^2$ in \eqref{variance}.

\subsection*{Setting aside the exceptional vertices}
Call a row \emph{exceptional} if some full row misses it. Define
exceptional columns dually. Write $E,G$ for these sets and $P_0$
for the nonexceptional rows. We show $|E|,|G|<3K/2$.

A full row $i$ misses $\sum_{j\sim i}\lambda'_j-b$ rows, by counting
the other rows it meets. Since a column of positive defect contains
at most $q$ marks, the sum of these counts over all full rows is at most
\[
 q\sum_j\lambda'_j-bh
 \le q((q+1)b+t)-ba
 = q(bc+t)+b(b+c+t-1)\le(q+m)K.
\]
Here $h\ge a$ since $P=0$, and $b+c+t-1\le K$.
The dual estimate holds for full columns.

If full row $i$ misses row $x$, every full column $j$ through $x$
satisfies $(WM)_{ij}\ge1$. By \eqref{commute}, $(MW')_{ij}\ge1$,
so $j$ misses a column through $i$. Thus every full column meeting an exceptional row misses some column.
If $d=\lceil3K/2\rceil$ rows were exceptional, counting their full
neighbours by the dual of \eqref{variance} and subtracting pairwise
intersections would give at least
\[
 d\left(q+1-m-\sqrt{V_0/d}-(d-1)/2\right)>(q+m)K
\]
such columns, a contradiction. For $K\ge3$ the bracket exceeds
$q-K-q/6\ge13q/18$ since $m-1\le K/4$ and $q\ge27$, while
$m<q/12$. For $K=1,2$ use $m\le1$, $d=K+1$ and $q\ge9K$.
This proves $|E|,|G|<3K/2\le q/6$.

Call a full column \emph{intact} if it avoids $E$. Each full row
missing another row meets $G$, since the column through $i$ missed
by $j$ above belongs to $G$. Dually every intact column meets every
other column. Each row in $P_0$ shares at most one column with each
row in $E$, so it meets more than $11q/18-|E|>4q/9$ intact columns.

\subsection*{When ordinary rows miss one another}
Degrees and meetings still refer to $M$. Write $W_*=W[P_0,P_0]$.
For full $i\in P_0$ its $i$th row is zero, since every row missed
by $i$ is exceptional. For every intact column $j$,
\begin{equation}
 \sum_{x\sim j} W_{ix}=\lambda_i\quad(i\in P_0),\qquad
 \sum_{x\sim j}\lambda_x=c. \label{intact}
\end{equation}
For ordinary $i\in P_0$, let $C_i$ be the support of its row in $W_*$.
All its members are nonfull, and each intact column meets $C_i$ once.

We claim that ordinary $i,j\in P_0$ missing one another have $C_i=C_j$.
Call a row \emph{bad} if it belongs to a pair violating this claim.
First we show that any two distinct sets $C_i,C_j$ differ substantially.
Put $s=\sqrt K$ and
\[
 d=5q/6+1-7s/3 .
\]
If $x\in C_j\setminus C_i$, every intact column through $x$ gives
a distinct member of $C_i\setminus C_j$. Thus both differences have
size above $4q/9$. If $z$ is the smaller size, average the number
of intact columns through the larger difference. By Cauchy--Schwarz
and the dual of \eqref{variance},
\[
 z\ge q+1-m-|E|-\sqrt{V_0/z}>5q/6+1-s-\sqrt{V_0/z}.
\]
Using $z>4q/9$ gives $z>5q/8$ since $\sqrt{V_0/z}<8s/5$.
Using this improved bound gives $z>d$ since $\sqrt{V_0/z}<4s/3$.

For a violating pair $i,j$, more than $d-u$ members $x$ of
$C_i\setminus C_j$ are ordinary. Each misses $i$ and meets $j$,
so $C_x\ne C_i$. Hence each is bad and meets at least $d$ members of
$C_i$, namely those in $C_i\setminus C_x$.

\subsection*{Counting the forced meetings}
Write $D_j=q+1-x_j\le s+\epsilon_j$. This counts the nonfull rows
on column $j$ plus its defect $\lambda'_j$. For ordinary $i\in P_0$ put
\[
 p_i=\sum_{z\in G,\ z\sim i}D_z .
\]
Each $z$ contributes $D_z$ at most $D_z$ times. Thus
\begin{equation}
 \sum_i p_i\le\sum_{z\in G} D_z^2
 \le3K|G|+\tfrac32 V\le qK/2+\tfrac32 V. \label{chargefull}
\end{equation}
If there is a bad row, take one minimising $p_i$. By the preceding
paragraph we can choose a set $A$ of bad ordinary members of $C_i$,
each meeting at least $d$ other members of $C_i$, with
\[
 a'=|A|=\lfloor d-u\rfloor+1,\qquad 0<d-u<a'\le5q/6.
\]
Indeed $u\le K\le q/9$ and $s\ge1$. Let $y_j$ count members of $C_i$
and $z_j$ members of $A$ on column $j$. We need at least $a'd$ ordered
meetings, counted by $\sum_j z_j(y_j-1)$.

\textit{Full columns.}
For full $j$, every column missed by $j$ belongs to $G$. Thus
\eqref{commute} gives
\[
 y_j\le(WM)_{ij}=1+\sum_{z\in G,\ z\sim i}W'_{zj}.
\]
For $x\in A$ and any column $z$, the same identity gives
\[
 (MW')_{xz}=(WM)_{xz}-\lambda_x+\lambda'_z\le D_z .
\]
Indeed $x\notin E$ misses no full row, and subtracting $\lambda_x$
covers any diagonal contribution. Summing the bound on $y_j-1$
over full $j$ through $x$ and extending the inner sum to all columns
by nonnegativity gives at most $p_i$. Full columns therefore account
for at most $a'p_i$ meetings.

\textit{Nonfull columns.}
Here $z_j\le y_j\le s-1+\epsilon_j$. Using
$z_j\epsilon_j\le z_j^2/4+\epsilon_j^2$ gives
\[
 z_j(y_j-1)\le(s-2)z_j+z_jy_j/4+\epsilon_j^2
 \quad\Longrightarrow\quad
 3z_j(y_j-1)\le(4s-7)z_j+4\epsilon_j^2 .
\]
Each ordinary row $x$ meets at most $s-1+\epsilon'_x$ nonfull columns,
where $\epsilon'_x$ is the dual of $\epsilon_j$. Hence
$\sum_{j\ {\rm nonfull}}z_j\le(s-1)a'+\sqrt{a'V_0}$.

By minimality, $a'p_i\le\sum_{x\in A}p_x\le qK/2+3V/2$ by
\eqref{chargefull}. Also $\sqrt{a'V_0}\le qs$. Adding the counts,
using $a'\le5q/6$ and writing $v_+=\max\{v,0\}$ gives
\[
 d(d-u)<a'd\le qK/2+\tfrac{17}6 V+\tfrac{(4s-7)_+}{18}q(11s-5).
\]
By \eqref{variance2} we can replace $V$ by $V_0$ and $d(d-u)$ by $d^2$
since $17q/6>d$. But $V_0\le10qK/9$ and
$d^2/q\ge25K/4+5/3-35s/9$. This would give
\[
 281s^2-420s+180\le6(4s-7)_+(11s-5).
\]
The left side is positive for $s\ge1$, and subtracting the right side
when $4s\ge7$ gives $17s^2+162s-30>0$. This proves the claim.

\subsection*{Reconstructing the plane}
Apply Lemma~4 to the rows in $P_0$,
keeping all columns. This discards $b+|E|<5K/2<q+1$ rows from the
target plane. Full rows in $P_0$ meet every other retained row, and
each column contains more than $11q/18-|E|>0$ such full rows.
The intact columns are test columns, since they lose no incidences.
There are at least $8q^2/9$ full columns by the dual bound on $a$,
hence at least $8q^2/9-(q+1)|E|>K(q+1)$ intact ones. Thus one avoids
all rows of defect at least two. Through each such row in $P_0$
there are more than $4q/9>K$ intact columns, of which each other
row excludes at most one. This proves conditions 1 and 2. The claim
just proved gives condition 3.

To restore $E$, regard the columns of the resulting plane as points
and the rows as lines. Each discarded row has at least $q-u\ge q-K$
marks. All lines joining pairs of its points must be among the
$b+|E|<q-K$ added lines, by rectangle-freeness. Thus these points
are collinear as in Section~\ref{above}. Two discarded rows assigned the same line
would share at least $2(q-K)-(q+1)>1$ points. The assignments are
therefore forced and distinct, proving unique completion. \hfill$\square$

Take $z(b,c)=0$ if $bc=0$. When planes of order $q$ exist, let $I_q(b,c)$
be the maximum number of incidences between $b$ points and $c$ lines in any such plane.

\textbf{Corollary 6.}
\emph{For integers $q\ge2$ and $0\le b,c\le\sqrt q/3$,}
\[
 z(N-b,N-c)\le(q+1)(N-b-c)+z(b,c).
\]
\emph{If a plane of order $q$ exists, the exact value is
$(q+1)(N-b-c)+I_q(b,c)$ and every extremal array is obtained by a
deletion realising $I_q(b,c)$. If no plane of order $q$ exists,}
\[
 (q+1)(N-b-c)-z(N-b,N-c)>q/9-\max\{b,c\}^2.
\]

\emph{Proof.}
Write $B=(q+1)(N-b-c)$.
Any array with at least $B$ marks completes by Theorem~5 with $t=0$.
Its retained submatrix in the plane has $B+e$ incidences, where
$e\le I_q(b,c)\le z(b,c)$ counts incidences among the omitted vertices.
A deletion realising $I_q(b,c)$ attains $B+I_q(b,c)$, so every extremal
array retains all these incidences. If no plane exists, Theorem~5
with $t=\lfloor q/9\rfloor-\max\{b,c\}^2$ gives the stated gap. \hfill$\square$

\textbf{Eight and eleven deletions.}
Take $b=c=r$. For $r=8$, $q\ge576$ and for $r=11$, $q\ge1089$,
Corollary~6 gives an excess of at most $24$ and $39$, respectively,
over $(q+1)(N-2r)$. Both bounds are attained over sufficiently large
powers of three. In $\PG(2,3)$ take the four points of a line and one
point off it, together with the line and the four joins to the last point.
Delete this configuration for $r=8$. For $r=11$ delete two points and
two lines with three mutual incidences. The remaining squares have
$52-40+12=24=z(8)$ and $52-16+3=39=z(11)$ marks
\cite[Table~1]{DDR}. Embedding them in $\PG(2,3^i)$ proves equality
for eight deletions when $i\ge6$ and for eleven when $i\ge7$.

\section{Limits of completion and further questions}\label{limits}
\paragraph{How far does completion hold?}
Take lines as rows and points as columns. Delete $b$ lines and $c+1$
points with $e$ mutual incidences from a plane of order $q$. There remain
\[
 E=q(N-b)+q^2-(q+1)c-b+e
\]
marks. If $E>q(N-b)$, some row is full. Appending a column with a
single mark in that row gives a rectangle-free $(N-b)\times(N-c)$ array
with
\[
 (q+1)(N-b-c)+e-q
\]
marks. Its row of degree $q+2$ precludes completion.

We can keep all degrees at most $q+1$ and obtain the same count by
adapting a construction of Stinson \cite[Lemma~3.2]{Stinson}.
Suppose $b\le q$ and
\begin{equation}\label{switch}
 (q+1)c+b-e<q^2-q.
\end{equation}
Then $E>q(N-b)+q$, so at least $q+1$ rows are full. A deleted point
lies on some retained line $R$, which now has at most $q$ points.
Every full row meets $R$, so two full rows $L,K$ meet $R$ at the
same point $x$. Erase $x$ from $L$ and append a column marked only
in $L$ and $R$. This adds one mark in total and creates no rectangle,
since $L$ and $R$ have lost their only common point. Now $L$ and $K$
are full and disjoint, ruling out every completion.

\textit{Every split of $q$.}
Suppose a plane of order $q\ge3$ exists. For $b+c+t=q$ with
$b,c,t\ge0$, we may take $b\ge c$
by transposition. Delete $b$ lines through one point, that point and
$c$ further points on the first deleted line. If $b=0$, delete just
one point. Then $e=b+c$, and \eqref{switch} holds since $c\le q-2$.
The resulting array has $(q+1)(N-b-c)-t$ marks. Thus Theorem~3 is
sharp even with the degree restriction for $q^2+1\le m\le N$.

\textit{A triangle.}
In a plane of order $q\ge6$, delete the three sides and three vertices of a triangle.
Here $b=3$, $c=2$, $e=6$ and \eqref{switch} holds. Taking $t=q-6$
shows that $b+c+t<q$ alone does not suffice for completion.

\textit{Square arrays.}
For $q=s^3$ with $s$ a prime power, in $\PG(2,s)\subset\PG(2,q)$ choose $s-1$ points
on a line and one point off it. Take that line and the $s-1$ joins to
the last point. The complementary block in $\PG(2,s)$ has side $s^2+1$
and $(s+1)(s^2-s+1)+3(s-1)=q+3s-2$ incidences. Omit a row of minimum
degree from this block. Its degree is at most $s$, since
$q+3s-2<(s+1)(s^2+1)$. Now $b=c=s^2=q^{2/3}$ and $e\ge q+2s-2$,
so \eqref{switch} follows from $s^5(s-1)>2s^2-2s+2$.
The array exceeds the baseline $(q+1)(N-b-c)$ by at least $2s-2$ marks.

\newpage
\paragraph{Two nested subplanes.}
For a prime power $v$ put
\[
 q=v^6,\quad \ell=\lfloor(v-1)/2\rfloor,\quad d=v^4-\ell.
\]
There is a rectangle-free square of side $N-d$ with all degrees at
most $q+1$ and more than $(q+1)(N-2d)$ marks that admits no completion.

Write $P=\PG(2,v)\subset Q=\PG(2,v^2)\subset\PG(2,q)$.
Select all $v^4-v$ points and all $v^4-v$ lines of $Q$ outside $P$.
Each line of $P$ contains $v^2-v$ of the selected points, so the
selected points and lines have
\[
 (v^4-v)(v^2+1)-(v^2+v+1)(v^2-v)=q-v^3
\]
mutual incidences.

In $P$ add $v-\ell$ points on a line and one point off it, together
with the line and the $v-\ell$ joins to the last point. Each added
point lies on $v^2-v$ selected lines outside $P$. The resulting block
has side $d+1$ and incidence count
\[
\begin{aligned}
 w&=q-v^3+2(v^2-v)(v+1-\ell)+3(v-\ell)\\
  &=q+v^3+v-\ell(2v^2-2v+3)>q+v^2+1,
\end{aligned}
\]
since $2\ell\le v-1$. As $w<(d+1)(v^2+1)$, we can omit a row of
degree at most $v^2$, leaving $e>q+1$ incidences. Use \eqref{switch}
with $b=c=d$, since $(q+2)d<q^2$.

Do extremal arrays at these sizes always complete? Does completion
hold for $b=c=o(q^{2/3})$ and $t=o(q)$?

\paragraph{Related work.}
The companion paper \cite[Proposition~7 and the following construction]{Davies}
uses these two blocks to show the limits
of bounding colour classes separately. It also gives a direct proof of
a special case of Lemma~4 for square arrays with degrees $q$ and $q+1$.

\paragraph{Formal verification.}
The Lean 4.37.0 formalisation proves the bounds, the characterisations of
equality, the uniqueness statements and the counterexamples. It also
proves the obstruction for $q\equiv6\pmod{36}$ by a character sum.
The proofs, computational checks and build instructions are available at
\url{https://github.com/jasondavies/projection-plane-completion}.

\paragraph{Use of AI.}
Jason Davies initiated and directed the investigation. OpenAI's Codex
assisted with the mathematics, the Lean proofs and the preparation
and revision of this manuscript.

\end{document}